\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[margin=1.08in]{geometry}
\usepackage{indentfirst,xcolor}
\definecolor{linkblue}{RGB}{25,65,115}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue]{hyperref}
\hypersetup{
  pdftitle={Quantum Laurent positivity for mutation-acyclic cluster algebras},
  pdfsubject={Quantum Laurent positivity}
}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\Q}{\mathbb Q}

\newcommand{\F}{\mathbb F}

\newcommand{\bt}{\widetilde B}
\newcommand{\gtil}{\widetilde g}
\newcommand{\gmod}{\text{-}\mathrm{gmod}}

\newcommand{\qgr}{\mathsf q}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\sch}{\operatorname{sch}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\hd}{\operatorname{hd}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\END}{\operatorname{END}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Mat}{\operatorname{Mat}}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\id}{\operatorname{id}}

\newcommand{\ee}{\mathbf e}
\newcommand{\ii}{\mathbf i}
\newcommand{\jj}{\mathbf j}
\newcommand{\ba}{\mathbf a}
\newcommand{\bb}{\mathbf b}

\newcommand{\ang}[2]{\langle #1,#2\rangle}
\title[Mutation-acyclic quantum positivity]
{Quantum Laurent positivity for mutation-acyclic cluster algebras}
\author{Qiyue Tang}
\address{Zhili College, Tsinghua University, Beijing 100084, China}
\email{tangqy24@mails.tsinghua.edu.cn}
\makeatletter
\renewcommand{\@setauthors}{%
  \begin{center}
    \color{linkblue}\normalsize generated by Qiyue Tang\par
    \medskip
    \begin{minipage}{0.92\textwidth}
      \small\centering
      The main results of this paper were generated jointly using
      GPT-6-Astra and the Danus system.
      The manuscript was independently checked by a separate GPT-6-Astra
      reviewer and by Qiyue Tang's Danus system.
    \end{minipage}
  \end{center}}
\makeatother
\begin{document}
\begin{abstract}
We prove quantum Laurent positivity for mutation-acyclic
skew-symmetrizable cluster algebras of arbitrary finite rank.
For every integral compatible quantization with invertible frozen
variables, each cluster variable has a Laurent expansion with
coefficients in $\mathbb N[v^{\pm1}]$ in every seed.
For an indecomposable rigid representation of an acyclic valued quiver,
we identify its Hall shuffle character with the character of a
self-dual simple quiver Hecke module. These modules are real and admit
affinizations; modules corresponding to the summands of a rigid direct
sum strongly commute. A Feigin localization and a comparison of graded
composition multiplicities establish positivity at an arbitrary
target seed.
\end{abstract}
\maketitle

\section{Introduction}

Quantum cluster algebras are generated by variables obtained through
iterated mutation. The quantum Laurent phenomenon states that every
cluster variable is a finite Laurent polynomial in the variables of any
seed \cite[Corollary~5.2]{BZ}. Quantum Laurent positivity asks whether,
when this expansion is written in normalized quantum monomials, each
coefficient is a Laurent polynomial in the quantum parameter with
nonnegative integer coefficients.

For classical cluster algebras, Lee and Schiffler proved positivity
for skew-symmetric cluster algebras of arbitrary rank
\cite[Theorem~1.1]{LS}. Davison established quantum Laurent
positivity for skew-symmetric quantum cluster algebras by
cohomological methods \cite[Theorem~2.4]{Davison}.

We write $n$ for the number of mutable directions.

Let $\bt\in\Mat_{m\times n}(\Z)$ have skew-symmetrizable principal part $B$, and let $\Lambda$ be an integral skew-symmetric matrix such that
\begin{equation}\label{eq:compatibility}
 \bt^T\Lambda=(D\ \ 0),\qquad D=\diag(d_1,\ldots,d_n),\quad d_i>0.
\end{equation}
Let $v$ be an indeterminate, and work over $\Z[v^{\pm1}]$.
When using \cite{BZ,Tran}, we identify their formal parameter
$q^{1/2}$ with $v$; this is separate from the finite-field
parameter $q$ used in Section~\ref{subsec:hall}.
We use the based quantum torus convention
\begin{equation}\label{eq:torus}
 M(a)M(b)=v^{a^T\Lambda b}M(a+b).
\end{equation}
Frozen variables are formal invertible generators of the based quantum torus.

A principal matrix is \emph{mutation-acyclic} if some matrix in its
mutation class has an acyclic oriented graph.

\begin{theorem}\label{thm:B}
In every mutation-acyclic quantum cluster pattern of finite rank, each cluster variable has a Laurent expansion with coefficients in $\N[v^{\pm1}]$ in every seed.
\end{theorem}

The representation-theoretic input for Theorem~\ref{thm:B} is the
following character identity. We use the finite-field valued-quiver
realization and the quiver Hecke parameters over an algebraically closed
field of characteristic zero fixed in Section~\ref{subsec:hall}.
Here $\Omega$ is the Hall-to-shuffle map; its value on $[V]^*$ is
understood generically, using the counting polynomials of rigid
representations, as explained in that section.

\begin{theorem}\label{thm:C}
For an indecomposable rigid representation $V$ of an acyclic valued quiver, there is a self-dual simple quiver Hecke module $L_V$ such that
\[
 \Omega([V]^*)=\ch_{t^{-1}}L_V.
\]
The module $L_V$ is real and admits an affinization. If $V_1,\ldots,V_s$ are indecomposable representations and $V_1\oplus\cdots\oplus V_s$ is rigid, the modules $L_{V_i}$ strongly commute and their ordered convolution is simple. Repeated isomorphism classes among the $V_i$ are allowed.
\end{theorem}

For an acyclic valued quiver over a finite field, the quantum cluster
character identifies isomorphism classes of indecomposable rigid
representations with non-initial quantum cluster variables
\cite[Theorem~1.1]{RupelCC}; the corresponding Feigin realization is
given in \cite[Main Theorem~2.9(b)]{BR}. The character identity in
Theorem~\ref{thm:C} is the indecomposable part of Rupel's
Conjecture~8.2 in \cite{Feigin}. Rupel proved this conjecture for equal
vertex weights \cite[Theorem~8.4]{Feigin}. Here we treat general
valuations and obtain the affinization and commutation properties needed
for the positivity argument. The categorical passage to Laurent
expansions uses the localizations of \cite{K1,K2}; simplicity of
convolutions is obtained from the normal-sequence criterion
\cite[Lemma~2.10]{K3}.

The proof proceeds through two categorical constructions.
In Section~\ref{sec:representations}, stability places the Hall character
of a rigid indecomposable in a single semicuspidal direction.
A support lemma and an extremal word identify the corresponding simple
character. Reflection then supplies affinizations, which allow us to
turn Hall commutation identities into simple convolutions.
Section~\ref{sec:feigin} realizes these objects in a localized category
and identifies its Grothendieck ring with a subalgebra of the Feigin torus.

In infinite irreducible type, for a variable $X$ and a target cluster
$T$, a Coxeter belt supplies an acyclic reference seed relative to
which $X$ and every member of $T$ are noninitial. The other types
reduce to this case by adjoining and then freezing one vertex. The cluster-character correspondence now lifts
$X$ to a simple object and the mutable variables of $T$ to strongly
commuting simples. Frozen variables lift to invertible objects.
After clearing mutable Laurent denominators, each target monomial is
a simple class, while the left-hand product is an object of finite
length. Comparing its composition multiplicities proves positivity.
Coefficient transport returns the result to the prescribed quantization.
Section~\ref{sec:proof} carries out this argument.

\section{Quantum seeds and coefficient transport}
\label{sec:prelim}
\subsection{Quantum seeds and normalization}

A toric frame has based monomials $M(a)$, $a\in\Z^m$, satisfying \eqref{eq:torus}. Mutable labels are $1,\ldots,n$. For a column $\bt_k$, write $[\bt_k]_+$ for its componentwise positive part. Mutation at $k$ replaces $X_k=M(\ee_k)$ by
\begin{equation}\label{eq:mutation}
 X_k'=M(-\ee_k+[\bt_k]_+)+M(-\ee_k+[-\bt_k]_+).
\end{equation}
The other generators are retained, and the matrix and form mutate according to the usual BZ rules \cite{BZ}.

The initial torus carries the $\Z$-linear bar anti-involution
defined by
\[
 \overline{v^rM(a)}=v^{-r}M(a),\qquad
 \overline{AB}=\overline B\,\overline A.
\]
For the pairwise quasi-commuting generators of any one seed,
the normalized monomial is
\[
 M(a)=v^{-\sum_{i<j}a_i a_j\lambda_{ij}}
       X_1^{a_1}\cdots X_m^{a_m}.
\]
If these generators are fixed by bar, reversing their order
cancels the change in the normalization factor, so $M(a)$
is also fixed, including when some $a_i$ are negative.
Equation~\eqref{eq:mutation} therefore propagates bar invariance
along every mutation word. All cluster variables are fixed by
the bar associated with the initial seed; see also
\cite[Proposition~6.2 and Remark~6.4]{BZ}.

\subsection{Transport between compatible realizations}

\begin{lemma}\label{lem:transport}
Fix $B,D$ as in \eqref{eq:compatibility}, a finite mutation word,
and a mutable output label $j\in\{1,\ldots,n\}$.
All realizations below start with principal part $B$ and
compatible diagonal $D$, and use this same word and label.
Set
\[
 P=\binom{B}{I_n},\qquad
 \Lambda_P=\begin{pmatrix}0&-D\\D&-DB\end{pmatrix}.
\]
Let $M_P$ be the initial toric frame of this principal realization,
and let $g\in\Z^n$ be the classical $g$-vector of the chosen
output variable relative to the initial seed. Write
\[
 X^P=\sum_{e\in\N^n}C_e(v)M_P((g,0)+Pe).
\]
Here $C_e(v)\in\Z[v^{\pm1}]$, and only finitely many
coefficients are nonzero.
For every compatible realization with the same $B,D$, the corresponding variable is exactly
\begin{equation}\label{eq:transport}
 X=\sum_e C_e(v)M(\gtil+\bt e),
\end{equation}
Here $M$ is the initial toric frame of the chosen realization,
and $\gtil\in\Z^m$ is the extended classical $g$-vector of the
corresponding output variable, as defined in
\cite[Definition~3.7]{Tran}.
Its first $n$ coordinates are $g$; its frozen coordinates
are the exponents of the inverse tropical denominator in
the classical separation formula.
Both exponent maps are injective.
\end{lemma}

\begin{proof}
Since $B^TD=-DB$, the matrix $\Lambda_P$ is skew-symmetric and
$P^T\Lambda_P=(D\ \ 0)$.
Let $\mathcal T_{DB}$ be the based quantum torus over
$\Z[v^{\pm1}]$ with basis $\{Z(e):e\in\Z^n\}$ and multiplication
\[
 Z(e)Z(f)=v^{e^TDBf}Z(e+f).
\]
Let $\mathcal T_P$ and $\mathcal T_M$ denote the initial
based quantum tori with bases
$\{M_P(a):a\in\Z^{2n}\}$ and $\{M(a):a\in\Z^m\}$,
respectively.
Define $\Z[v^{\pm1}]$-linear maps
\[
 \iota_P:\mathcal T_{DB}\longrightarrow\mathcal T_P,
 \qquad
 \iota_{\bt}:\mathcal T_{DB}\longrightarrow\mathcal T_M
\]
by their values on basis elements:
\[
 \iota_P(Z(e))=M_P(Pe),\qquad
 \iota_{\bt}(Z(e))=M(\bt e)
 \quad(e\in\Z^n).
\]
Compatibility gives
\[
 P^T\Lambda_PP=DB=\bt^T\Lambda\bt.
\]
Thus, for all $e,f\in\Z^n$,
\[
 \begin{aligned}
 \iota_{\bt}(Z(e))\iota_{\bt}(Z(f))
 &=M(\bt e)M(\bt f)\\
 &=v^{e^TDBf}M(\bt(e+f))\\
 &=\iota_{\bt}(Z(e)Z(f)).
 \end{aligned}
\]
The same calculation applies to $\iota_P$, and both maps
send $Z(0)$ to $1$. Hence they are unital
$\Z[v^{\pm1}]$-algebra homomorphisms.

By \cite[Theorem~5.3(1),(2)]{Tran}, with its parameter
$q^{1/2}$ identified with $v$, there is a common left quantum
$F$-polynomial
\[
 F=\sum_{e\in\N^n}f_e(v)Z(e),\qquad f_e(v)\in\Z[v^{\pm1}],
\]
with finite support, such that
\[
 X^P=\iota_P(F)M_P((g,0)),\qquad
 X=v^s\iota_{\bt}(F)M(\gtil)
\]
for some $s\in\Z$.
The first $n$ coordinates of $\gtil$ are $g$, so
\[
 (\bt e)^T\Lambda\gtil=e^TDg,\qquad
 (Pe)^T\Lambda_P(g,0)=e^TDg.
\]
Consequently,
\[
 C_e(v)=v^{e^TDg}f_e(v),\qquad
 X=\sum_e v^sC_e(v)M(\gtil+\bt e).
\]
Here coefficient comparison in the principal realization is
valid because $(g,0)+Pe=(g+Be,e)$ determines $e$.

For the other exponent map, if $\bt h=0$, then
\[
 0=(\bt h)^T\Lambda=h^T(D\ \ 0),
\]
so $h=0$ since $D$ is invertible.
Thus both expansions have distinct based monomials.
Bar invariance of the output variables, applied in their
respective initial tori, now gives
\[
 C_e(v^{-1})=C_e(v),\qquad
 v^sC_e(v)=v^{-s}C_e(v^{-1}).
\]
Since $X^P\ne0$, some $C_e(v)$ is nonzero. For this $e$,
\[
 (v^s-v^{-s})C_e(v)=0.
\]
The ring $\Z[v^{\pm1}]$ is an integral domain and $v$ is
indeterminate, hence $s=0$. This proves \eqref{eq:transport}.
\end{proof}

To compare Laurent expansions at a specified target, we root the pattern
at that target and apply Lemma~\ref{lem:transport} to a word leading to the
variable to be expanded. Frozen coordinates remain part of the exponent
vector. We shall also need to double the compatible diagonal when passing
to the Feigin realization. The next lemma removes this change of parameter;
``canonical'' refers to the pair $(P,\Lambda_P)$ in Lemma~\ref{lem:transport}.

\begin{lemma}\label{lem:descent}
Fix $B,D$ as in \eqref{eq:compatibility}, a finite mutation word,
and a mutable output label. Let $X^D$ and $X^{2D}$ be the
corresponding cluster variables in the canonical realizations for
$D$ and $2D$, with indeterminates $v$ and $u$, respectively.
Write their Laurent expansions in the respective initial based
tori as
\[
 X^D=\sum_{a\in\Z^{2n}}c_a^D(v)M_D(a),\qquad
 X^{2D}=\sum_{a\in\Z^{2n}}c_a^{2D}(u)M_{2D}(a),
\]
where $M_D$ and $M_{2D}$ are the initial toric frames. Then
\[
 c_a^{2D}(u)=c_a^D(u^2)\qquad(a\in\Z^{2n}).
\]
In particular, one expansion has nonnegative Laurent coefficients
if and only if the other does.
\end{lemma}
\begin{proof}
The two realizations have the same exchange matrix $P$, and their
forms satisfy $\Lambda_P(2D)=2\Lambda_P(D)$. Thus the assignment
\[
 f(v)M_D(a)\longmapsto f(u^2)M_{2D}(a)
 \qquad\bigl(f(v)\in\Z[v^{\pm1}]\bigr)
\]
extends additively to an injective homomorphism of based quantum
tori: multiplication agrees by \eqref{eq:torus}, and injectivity
follows from the independence of the based monomials and the
injectivity of $f(v)\mapsto f(u^2)$. It extends to their fraction
skew fields and intertwines mutation by \eqref{eq:mutation}.
Induction along the fixed word therefore sends $X^D$ to $X^{2D}$.
Comparing coefficients in the initial based torus gives the
stated identity. Finally, substitution $v=u^2$ doubles each
exponent of a coefficient polynomial without changing its integer
coefficient, which proves the equivalence of positivity.
\end{proof}

\section{Rigid representations and simple characters}
\label{sec:representations}

The proof of Theorem~\ref{thm:C} has three parts. First, stability and
semicuspidal decomposition show that a rigid Hall character is a scalar
multiple of one simple character. An extremal word determines that scalar.
We then construct an affinization and use Hall multiplication to treat
rigid direct sums.

\subsection{Hall and shuffle conventions}
\label{subsec:hall}

Let $Q$ be a finite acyclic valued quiver with vertex set $I$, realized over the vertex
fields $\F_{q^{d_i}}$. Write $S_i$ for the simple representation at
vertex $i$ and $\alpha_i=\dim S_i$. Dimension vectors record dimensions
over the vertex fields and belong to
$Q_+=\bigoplus_i\Z_{\geq0}\alpha_i$; we also use
$Q_\Q=\bigoplus_i\Q\alpha_i$. A representation is \emph{rigid} if
$\Ext^1(V,V)=0$. The Euler form uses dimensions over $\F_q$:
\[
 E(\dim V,\dim W)=\dim_{\F_q}\Hom(V,W)
                         -\dim_{\F_q}\Ext^1(V,W).
\]
For the exchange matrix $B$ of $Q$, our conventions are
\[
 A=2I-|B|,\qquad
 E(\alpha_i,\alpha_j)=
 \begin{cases}d_i,&i=j,\\-[d_i b_{ij}]_+,&i\ne j.\end{cases}
\]
The symmetric form satisfies
\[
 (\alpha_i,\alpha_j)=E(\alpha_i,\alpha_j)+E(\alpha_j,\alpha_i)=d_i a_{ij}.
\]
Put $t=q^{1/2}$ for finite-field specializations. In generic expressions
$t$ is formal; we set $t=u^2$ and work over $\Q(u)$ to allow half-integral
powers of $t$.

We use quiver Hecke algebras over an algebraically closed field $k$ of
characteristic zero, with grading parameter $\qgr=t^{-1}$. For
$\nu\in Q_+$, write $R(\nu)$ for the algebra, $e_{\jj}$ for a word
idempotent, and $L\circ N$ for induction. We label $R(\nu)$-modules by
$\nu$, so $\wt L=\nu$ here; their weight in \cite{K1,K2} is $-\nu$.
Write $R\gmod=\bigoplus_{\nu\in Q_+}R(\nu)\gmod$ for the category
of finite-dimensional graded modules. The finitely generated modules
used for affinizations need not be finite-dimensional. The parameters are those
of \cite[Section~8]{Feigin}:
\[
 Q_{ij}(x,y)=
 \begin{cases}
 0,&i=j,\\
 1,&i\ne j,\ a_{ij}=0,\\
 \varepsilon_{ij}(x^{-a_{ij}}-y^{-a_{ji}}),&a_{ij}<0,
 \end{cases}
 \qquad
 \varepsilon_{ij}=1=-\varepsilon_{ji}
 \quad\text{if }\Ext^1(S_i,S_j)\ne0.
\]
These polynomials satisfy $Q_{ij}(x,y)=Q_{ji}(y,x)$ and are
homogeneous of degree $-2(\alpha_i,\alpha_j)$ for
$\deg x=2d_i$, $\deg y=2d_j$, with nonzero pure power coefficients
on every edge. The character and crystal results of \cite{LV} hold
for this choice of parameters; see \cite[Remark~1.37]{TW}.

The parameter and endpoint conventions used below are summarized here:
\[
\begin{array}{c|c}
\text{BZ torus parameter}&v\\
\text{finite-field size}&q\\
\text{Hall parameter}&t=q^{1/2}\ \text{at finite-field specializations}\\
\text{formal scalar extension}&t=u^2\\
\text{KLR grading parameter}&\qgr=t^{-1}=u^{-2}\\
\text{KLR weight}&\wt L=\nu
\end{array}
\]
Hall flags are descending, so left word prefixes record quotients.
We use left KLR restriction; standard graded duality preserves word order.

A word $\jj=(j_1,\ldots,j_h)$ has weight
$\sum_a\alpha_{j_a}$. For a finite-dimensional graded $R(\nu)$-module
$L$, its character is
\[
 \ch_{\qgr}L=\sum_{\jj}\left(\sum_{r\in\Z}
           \dim_k(e_{\jj}L)_r\,\qgr^r\right)\jj.
\]
Its word support consists exactly of the nonzero word spaces. A grading
shift multiplies the character by a power of $\qgr$. Self-duality means
duality under the graded $k$-dual with the action induced by the
anti-involution fixing the KLR generators \cite[Section~1.2]{K1}; this
duality does not reverse the word.

For a representation $V$ of dimension $\nu=\sum_i\nu_i\alpha_i$, let
$\delta_{[V]}$ be the dual Hall basis element corresponding to its
isomorphism class. We use Rupel's normalization
\cite[Section~5.1]{Feigin}:
\[
 [V]^*=t^{-\frac12E(\nu,\nu)+\frac12\sum_i d_i\nu_i}\delta_{[V]}.
\]
The word $\jj$ records the order of the simple quotients in a flag.
The Hall shuffle character packages the counts of all such flags, while
the KLR character records the graded dimensions of the corresponding
word spaces. The Euler factors below fix the normalization needed to
compare these two types of coefficients.
Let $\mathcal F_{\jj}(V)$ denote the descending flags
\[
 V=V^0\supset V^1\supset\cdots\supset V^h=0,
 \qquad V^{a-1}/V^a\simeq S_{j_a}.
\]
The Hall shuffle character \cite[(7.2) and Theorem~7.1]{Feigin} is
\begin{equation}\label{eq:hall-character}
 F_V=\Omega([V]^*)
 =\sum_{\jj}t^{-\sum_{a<b}E(\alpha_{j_b},\alpha_{j_a})}
       |\mathcal F_{\jj}(V)|\,\jj.
\end{equation}

For example, $S_i$ has just one such flag, with word $(i)$, so
$F_{S_i}=(i)$. This is also the character of the one-dimensional
$R(\alpha_i)$-module concentrated in degree zero, on which the polynomial
generator acts by zero. For larger weights the two character maps use
different product normalizations, as follows.

The symmetric shuffle product of \cite[Section~6]{Feigin} differs from
the usual KLR character product \cite[Section~2.2]{LV}. For homogeneous
elements $f,g$ of weights $\nu,\mu$,
\[
 f*g=t^{-(\nu,\mu)/2}(f*_{\mathrm{KLR}}g).
\]
Indeed, a shuffle has KLR exponent equal to the sum of the pairings of
its inverted cross pairs, whereas the symmetric exponent subtracts
half the sum over all cross pairs. Set
\begin{equation}\label{eq:kappa}
 \kappa(\nu)=-\frac{(\nu,\nu)}4+\frac12\sum_i d_i\nu_i,
 \qquad \sch(L)=t^{\kappa(\nu)}\ch_{t^{-1}}L.
\end{equation}
Since $\kappa(\nu+\mu)-\kappa(\nu)-\kappa(\mu)=-(\nu,\mu)/2$,
the map $\sch$ is multiplicative for the symmetric shuffle product.
Also $2\kappa(\nu)\in\Z$ and $\qgr=u^{-2}$. We use this scalar
extension in Section~\ref{sec:proof}.

For indecomposable rigid $V$ of dimension $\nu$, the proof of
\cite[Corollary~7.8]{Feigin} constructs one generic quantum coordinate
algebra element, depending on the root datum and $\nu$. Its shuffle
image, denoted by $F_V$, has Laurent polynomial word coefficients in
$t$; at $t=\sqrt q$ it specializes to \eqref{eq:hall-character} for
the corresponding rigid representation over $\F_q$. Equivalently,
each flag count in that formula is replaced by its counting polynomial
at $q=t^2$. Thus a nonzero generic word coefficient remains nonzero
for all sufficiently large prime powers $q$. These specializations
are made on the Laurent polynomial coefficients of $F_V$.

To compare this generic element with KLR characters, extend scalars
by $t=u^2$ and $\qgr=u^{-2}$ to $\Q(u)$. By KLR categorification \cite[Theorem~1.2]{K1} and character injectivity
\cite[Theorem~3.1]{LV}, the character image in weight $\nu$ has a basis
given by the characters of self-dual simple modules, one representative
from each grading-shift class. Over $\Q(u)$, the symmetric character
image is generated by the one-letter words:
the quantum coordinate algebra is generated by its simple-root elements,
and $\kappa(\alpha_i)=0$. This is also the image of the shuffle embedding
in \cite[Theorem~6.10]{Feigin}. Thus the generic $F_V$ belongs to that
image. In fixed weight $\nu$, multiplication by $t^{\kappa(\nu)}$ does
not change the character span. Consequently $F_V$ is a finite
$\Q(u)$-linear combination of simple characters. We call such a
combination a \emph{virtual character}; its coefficients need not be
nonnegative.

\subsection{Stability and virtual semicuspidal characters}

A \emph{charge} is a real-linear map $c=\theta+\mathrm{i}h$ on the
real root space, with $h(\alpha_i)>0$ for every simple root. Thus every
nonzero positive weight has phase in $(0,\pi)$. A word of total weight
$\beta$ is \emph{semicuspidal} if each nonempty proper left prefix of
weight $\gamma$ satisfies
\[
 \arg c(\gamma)\le\arg c(\beta)
 \quad\Longleftrightarrow\quad
 \theta(\gamma)h(\beta)-h(\gamma)\theta(\beta)\ge0.
\]
A module is semicuspidal if every word in its character is semicuspidal.
When $\theta(\beta)=0$, this condition is simply $\theta(\gamma)\ge0$;
we then also say $\theta$ semicuspidal. This is the left-prefix convention
of \cite[Definitions~2.1 and~2.3]{TW}. Equivalently, every nonzero
restriction $\Res_{\gamma,\beta-\gamma}L$, with $0<\gamma<\beta$,
has $\arg c(\gamma)\le\arg c(\beta)$, since this restriction selects
exactly the words with left prefix weight $\gamma$. We use the same
phase order and the same left-to-right induction order as
\cite[Theorem~2.4]{TW}.
That paper works with finite-dimensional nilpotent modules
\cite[Definitions~1.41--1.42]{TW}. A finite-dimensional graded module
in our setting is nilpotent for the polynomial generators, since their
degrees are positive. Its grading does not affect word support, and
grading shifts do not affect semicuspidality.

For Hall characters, left prefixes in descending flags are quotients.
The following Euler-form calculation will make their inequalities strict.

\begin{lemma}\label{lem:stability}
Let $V$ be indecomposable and rigid, with $\nu=\dim V$. Define
\[
 \theta_\nu(x)=E(\nu,x)-E(x,\nu).
\]
Every nonzero proper subrepresentation $U$ satisfies
$\theta_\nu(\dim U)<0$. Every nonzero proper quotient has positive
$\theta_\nu$ weight.
\end{lemma}
\begin{proof}
By \cite[Theorem~3.4(1)]{RupelCC}, every nonzero endomorphism of $V$
is injective or surjective, hence invertible. Put $T=V/U$. Applying
$\Hom(-,V)$ gives
\[
 \Ext^1(V,V)\longrightarrow\Ext^1(U,V)
             \longrightarrow\Ext^2(T,V).
\]
Rigidity and heredity give $\Ext^1(U,V)=0$. A nonzero map $V\to U$
would yield a nonzero noninvertible endomorphism of $V$, so
$\Hom(V,U)=0$. Therefore, with dimensions taken over $\F_q$,
\[
 \theta_\nu(\dim U)
 =-\dim\Ext^1(V,U)-\dim\Hom(U,V)<0.
\]
The inclusion $U\hookrightarrow V$ gives strictness. Additivity and
$\theta_\nu(\nu)=0$ give the quotient assertion.
\end{proof}

Every proper nonempty prefix in the support of $F_V$ therefore has
positive $\theta_\nu$ weight. This also holds generically: a nonzero
counting polynomial is nonzero at all sufficiently large finite field
parameters, where Lemma~\ref{lem:stability} applies.

Perturb $\theta_\nu$ among real linear functionals vanishing on $\nu$,
preserving these finitely many strict inequalities, to obtain
\begin{equation}\label{eq:generic-charge}
 \ker\theta\cap Q_\Q=\Q\nu.
\end{equation}
Such a choice exists because the excluded loci are countably many proper
hyperplanes. Choose a real linear $h$ positive on the simple roots and
put $c=\theta+\mathrm{i}h$. Since $h(\nu)>0$, equation
\eqref{eq:generic-charge} gives $\ker c\cap Q_\Q=0$. Thus $c$ is
injective on the rational root space, and
\[
 \arg c(\gamma)<\arg c(\nu)=\pi/2
\]
for every proper nonempty prefix weight $\gamma$ in $F_V$.

The following support lemma passes from virtual characters to
semicuspidal simple characters.

\begin{lemma}\label{lem:virtual}
Let $c$ be injective on the rational root space. A finite virtual KLR
character of fixed weight whose nonzero words are all $c$ semicuspidal
lies in the linear span of $c$ semicuspidal simple characters.
\end{lemma}
\begin{proof}
Write the virtual character as
\[
 F=\sum_L a_L\ch_{t^{-1}}L,\qquad a_L\in\Q(u),
\]
using distinct simple modules up to grading shift and omitting zero
coefficients. There is nothing to prove if $F=0$.

\emph{The polygon of a simple module.}
By \cite[Theorem~2.4]{TW}, each $L$ is, up to shift, the simple head of
$L_1\circ\cdots\circ L_s$, where the $L_j$ are semicuspidal and
\[
 \beta_j=\wt L_j,\qquad
 \arg c(\beta_1)>\cdots>\arg c(\beta_s).
\]
In coordinates $(h,-\theta)$, define $P_L$ by the consecutive vertices
\[
 p_r=\left(h\left(\sum_{j=1}^r\beta_j\right),
          -\theta\left(\sum_{j=1}^r\beta_j\right)\right),
 \qquad 0\le r\le s.
\]
Its slopes $-\theta(\beta_j)/h(\beta_j)$ strictly decrease, so $P_L$
is concave. A word path joins the images of its consecutive prefix
weights. Semicuspidality puts each factor word below its chord.
For a prefix of a shuffle, let $x_j$ be the $h$-length taken from
the $j$th factor. Its height in these coordinates is at most
\[
 \sum_{j=1}^s\frac{-\theta(\beta_j)}{h(\beta_j)}x_j,
 \qquad 0\le x_j\le h(\beta_j),\qquad \sum_jx_j=x.
\]
At fixed $x$, this sum is maximized by filling the factors in decreasing
slope order: transferring available length from a smaller slope to a
larger one increases the sum. The maximum is the height of $P_L$ at $x$.
Thus every word path of the convolution, and hence of its quotient $L$,
lies below $P_L$.

The unmixing property \cite[Lemma~2.9 and the proof of Lemma~2.6]{TW}
also gives
\[
 \Res_{\beta_1,\ldots,\beta_s}L
 \simeq \qgr^{r_L}(L_1\boxtimes\cdots\boxtimes L_s),
 \qquad r_L\in\Z.
\]
On characters this restriction cuts words into blocks of the specified
weights; extend it linearly to virtual characters.

\emph{Eliminating a maximal polygon.}
Suppose some term has $s>1$. Choose a pointwise maximal polygon $P$
among such terms, and let $(\beta_1,\ldots,\beta_s)$ be its edge
weights. A semicuspidal term has the single chord as its polygon,
strictly below $P$ in the interior, so $P$ is maximal among all terms.
Since $\arg c(\beta_1)$ exceeds the total phase, the support hypothesis
gives
\[
 \Res_{\beta_1,\ldots,\beta_s}F=0.
\]
Any contributing simple term has a word path through every vertex of
$P$. Its polygon $P'$ dominates those vertices, and concavity then gives
$P'\ge P$ on every edge interval: a concave function lies above
the chord joining two of its points. Maximality forces $P'=P$.

Injectivity of $c$ recovers the block weights from the polygon's edges.
The uniqueness in Theorem~2.4 gives distinct ordered tuples of simple
factors for distinct terms with this polygon. Their tensor characters
are linearly independent, even after extending scalars to $\Q(u)$.
The displayed restriction formula therefore prevents their nonzero
coefficients from cancelling, a contradiction.
\end{proof}

\begin{proposition}\label{prop:real-root-character}
Let $V$ be indecomposable and rigid, with $\nu=\dim V$, and choose
$\theta$ as in \eqref{eq:generic-charge}. Then $\nu$ is a positive real
root, and there is a unique $\theta$ semicuspidal simple $L_V$ of
weight $\nu$ up to shift. Its self-dual representative satisfies
$F_V=\lambda_V(t)\ch_{t^{-1}}L_V$ for some
$\lambda_V(t)\in\Q(t)^\times$.
\end{proposition}
\begin{proof}
We first show that $\nu$ is a multiple of a positive real root, then
exclude nontrivial multiples. Rigidity gives
\[
 (\nu,\nu)=2E(\nu,\nu)=2\dim_{\F_q}\End(V)>0.
\]
Since $F_V\ne0$, Lemma~\ref{lem:virtual} and
\cite[Corollary~2.12]{TW} express $\nu$ as a sum of positive roots
of phase $\pi/2$. By \eqref{eq:generic-charge} these roots are positive
rational multiples of $\nu$, so each has positive norm. Positive
imaginary roots have nonpositive norm
\cite[Proposition~5.3.1(ii)--(iii)]{Kleshchev}: each is Weyl-conjugate to a
positive root $\gamma$ with $(\gamma,\alpha_i)\le0$ for all $i$, whence
$ (\gamma,\gamma)=\sum_i\gamma_i(\gamma,\alpha_i)\le0$.
Thus the roots in the sum are real. Each real root is a Weyl translate
of a simple root and hence is primitive, since the Weyl group acts by
integral automorphisms of the root lattice. Thus all are the same positive real root $\alpha$, and $\nu=k\alpha$ for some
$k\ge1$.

Corollary~2.12 gives exactly one semicuspidal simple, up to shift, at
each weight $k\alpha$: the only positive root on this ray is $\alpha$,
of multiplicity one. Hence $F_V$ is a nonzero scalar multiple of the
simple character at $k\alpha$ and has exactly its word support.

Let $L_\alpha$ be the semicuspidal simple of weight $\alpha$.
Every shuffle of its words has nonnegative $\theta$ weight at each
prefix, so all constituents of $L_\alpha^{\circ k}$ are semicuspidal.
If $k>1$, concatenating $k$ words of $L_\alpha$ gives a word of this
convolution with a proper prefix of weight $\alpha$ and $\theta(\alpha)=0$.
Since every constituent is a shift of the unique semicuspidal simple
at $k\alpha$, that word occurs in this simple, hence in $F_V$.
This contradicts the strict prefix inequality. Therefore $k=1$.
Choosing the self-dual representative $L_V$, we obtain
\begin{equation}\label{eq:unknown-scalar}
 F_V=\lambda_V(t)\ch_{t^{-1}}L_V.
\end{equation}
Here $\lambda_V(t)\in\Q(t)^\times$: compare any nonzero word coefficient
on both sides, which belong to $\Q(t)$.
\end{proof}

\subsection{The extremal word coefficient}

To determine the scalar in \eqref{eq:unknown-scalar}, we compare one
word coefficient, writing $[\mathbf w]F$ for the coefficient of the
word $\mathbf w$ in $F$. We use the factorial conventions
\[
 (r)!_z=\prod_{a=1}^r(1+z+\cdots+z^{a-1}),\qquad
 [r]_z!=\prod_{a=1}^r\frac{z^a-z^{-a}}{z-z^{-1}},
\]
with both empty products equal to $1$.

\begin{proposition}\label{prop:normalization}
For every indecomposable rigid $V$, the self-dual simple module $L_V$
constructed above satisfies
\begin{equation}\label{eq:hall-simple}
 \Omega([V]^*)=\ch_{t^{-1}}L_V.
\end{equation}
Equivalently, $\lambda_V(t)=1$ in \eqref{eq:unknown-scalar}.
\end{proposition}
\begin{proof}
\emph{The Hall coefficient.}
Choose a source topological order $i_1,\ldots,i_n$ for $Q$, and consider
\[
 \mathbf w=i_1^{\nu_{i_1}}\cdots i_n^{\nu_{i_n}}.
\]
For $0\le r\le n$, let $V^{(r)}$ have zero space at
$i_1,\ldots,i_r$ and the full space $V_j$ at every other vertex,
with the induced arrow maps. Every arrow goes from an earlier to a later
vertex in the chosen order, so $V^{(r)}$ is a subrepresentation.
The dimensions force these vertex spaces at the end of each color block;
hence any flag of word $\mathbf w$ has this same coarse flag.

Inside the $i_r$ block, earlier vertex spaces are zero and later ones
are full. Every $\F_{q^{d_{i_r}}}$-subspace $U\subseteq V_{i_r}$ is
therefore allowed: incoming maps have zero source, and outgoing maps
land in full target spaces. The same zero-source and full-target conditions apply to every species
structure map.
Successive quotients in the block are $S_{i_r}$ precisely when these
subspaces form a complete descending flag over $\F_{q^{d_{i_r}}}$.
Thus refinement gives a bijection
\[
 \mathcal F_{\mathbf w}(V)\simeq
 \prod_{i\in I}\operatorname{Flag}_{\F_{q^{d_i}}}(V_i),
\]
where a zero-dimensional space contributes
one flag. An $m$-dimensional space over $\F_{q^{d_i}}$ has $(m)!_{q^{d_i}}$ complete
flags: choose a hyperplane in $(q^{d_i m}-1)/(q^{d_i}-1)$ ways and continue inside
it. Consequently
\[
 |\mathcal F_{\mathbf w}(V)|=\prod_i(\nu_i)!_{t^{2d_i}}.
\]
For $r<s$, there is no arrow from $i_s$ to $i_r$, and hence
$E(\alpha_{i_s},\alpha_{i_r})=0$. The reverse Euler terms between
distinct blocks therefore vanish. Within
block $i$, $E(\alpha_i,\alpha_i)=d_i$, and there are
$\binom{\nu_i}{2}$ pairs. Using
\[
 t^{-d_i\binom{\nu_i}{2}}(\nu_i)!_{t^{2d_i}}
       =[\nu_i]_{t^{d_i}}!,
\]
we obtain
\begin{equation}\label{eq:extreme-hall}
 [\mathbf w]F_V=\prod_i[\nu_i]_{t^{d_i}}!.
\end{equation}

\emph{The simple-character coefficient.}
For a simple module $H$ of weight $\beta$, let $m$ be the largest
number of initial $i$'s in a supported word. The maximal left-block
restriction is
\[
 \Res_{m\alpha_i,\beta-m\alpha_i}H
       \simeq \qgr^a L(i^m)\boxtimes H_0
\]
for a simple $H_0$ and an integer $a$. Here $L(i^m)$ denotes the
self-dual single-color simple. This is the left-handed form of
\cite[Section~2.5.1(2)(b),(6)]{LV}: remove the entire maximal string
by the crystal restriction, then recover $H$ by the inverse crystal
induction. The left functors are (2.18)--(2.21) there, obtained from the
right functors by the word-reversing involution of Section~1.1.4.
The results cover symmetrizable Cartan data; Remark~1.3 of that paper
also allows the graded parameter generalization used here.

By \eqref{eq:unknown-scalar} and \eqref{eq:extreme-hall}, $\mathbf w$
occurs in $L_V$. Its first nonempty block contains all occurrences of
that color, so its length is a maximal left string. The restriction
above leaves a simple module whose support contains the remaining
blocks. Repeating, and omitting empty blocks, gives a single tensor
product of the $L(i^{\nu_i})$, up to one overall grading shift.

For color $i$, the nilHecke polynomial generators have degree $2d_i$.
The graded dimension of its simple module, in the self-dual shift, is
\[
 \qgr^{-d_i\binom{m}{2}}(m)!_{\qgr^{2d_i}}
       =[m]_{\qgr^{d_i}}!;
\]
see \cite[Section~2.4]{LV}. At $\qgr=t^{-1}$ this equals
$[m]_{t^{d_i}}!$. Whole-block restriction extracts this simple
factor once; forgetting that factor by repeated one-strand restriction
would instead retain its quantum-factorial graded dimension.

Restriction is compatible with the standard duality and retains the order of the blocks. The complete restriction is simple as a module over the tensor product algebra. If the shift is $r$, self-duality of $L_V$ and of the normalized tensor $S$ gives $\qgr^rS\simeq\qgr^{-r}S$. A nonzero finite-dimensional graded module has no nonzero grading period, so $r=0$. Therefore
\[
 [\mathbf w]\ch_{t^{-1}}L_V=\prod_i[\nu_i]_{t^{d_i}}!.
\]
Comparison with \eqref{eq:extreme-hall} proves the assertion.
\end{proof}

\subsection{Reflection and affinization}
\label{subsec:affinization}

A simple module $L$ is \emph{real} if $L\circ L$ is simple. We use the affinization condition of \cite[Definition~3.1]{K1}. It consists of a graded module $\Delta$ and a positive degree injective endomorphism $z$, with $\Delta$ finite free over $k[z]$, $\Delta/z\Delta\simeq L$, and
\[
 p_i=\sum_{\jj}\prod_{a:j_a=i}x_a e_{\jj}
\]
acting nontrivially for every color occurring in its weight. A real simple with an affinization is called affreal.

We construct the affinization needed for normalized $R$-matrices by
reflecting to a simple root and transporting the polynomial family $k[z]$
back along the reflection equivalences.

We use the graded monoidal equivalences in \cite[Theorems~1.4.1 and~3.2.10]{Murata}. The relevant categories consist of finitely generated graded modules with no word beginning in $i$, respectively no word ending in $i$. Reflection exchanges these categories, changes weight by $s_i$, and preserves finite-dimensional self-dual simple modules \cite[Proposition~4.1.3]{Murata}. We use version~4 throughout.

Here the admissible side is determined by the sign of
$\theta(\alpha_i)$: negative sign excludes words beginning in $i$,
and positive sign excludes words ending in $i$.

\begin{lemma}\label{lem:reflect-cusp}
Let $L$ be a $\theta$ semicuspidal simple of weight $\beta$, where $\theta(\beta)=0$ and $\theta(\alpha_i)\ne0$. Its image under the reflection equivalence on the admissible side is $\theta\circ s_i$ semicuspidal.
\end{lemma}
\begin{proof}
\emph{Case $\theta(\alpha_i)<0$.} No word of $L$ begins in $i$. Its reflection $N$ has no word ending in $i$, and $\theta'=\theta\circ s_i$ satisfies $\theta'(\alpha_i)>0$.

If $N$ is not semicuspidal, write its ordered semicuspidal factors as $L_1,\ldots,L_s$, with $s>1$, and put
\[
 A=L_1,\qquad U=L_2\circ\cdots\circ L_s,\qquad B=\hd U.
\]
Then $\theta'(\wt A)<0$. We claim that
\begin{equation}\label{eq:two-block-unmixing}
 \Res_{\wt A,\wt B}N\simeq A\boxtimes B,
\end{equation}
up to grading.

Consider the Mackey filtration of $\Res_{\wt A,\wt U}(A\circ U)$. In a mixed term, a nonzero suffix of $A$ would have the same weight as a sum of prefixes from the factors of $U$. Semicuspidality puts the suffix at a phase at least that of $A$, whereas every nonzero such prefix, and hence their sum, has strictly smaller phase. No mixed term can occur. The restriction is therefore $A\boxtimes U$.

The same separation applies to $A\circ B$: every word of $B$, being a word of the quotient of $U$, has prefixes of phase strictly smaller than that of $A$. Thus
$\Res_{\wt A,\wt B}(A\circ B)\simeq A\boxtimes B$.
The surjection $A\circ U\twoheadrightarrow A\circ B$ and the unique simple head of $A\circ U$ imply $\hd(A\circ B)\simeq N$. Exact restriction makes $\Res_{\wt A,\wt B}N$ a quotient of the simple module $A\boxtimes B$. This quotient is nonzero by Frobenius reciprocity applied to $A\circ B\twoheadrightarrow N$, proving \eqref{eq:two-block-unmixing}.

The phase of $A$ is greater than $\pi/2$, while that of color $i$ is less. Semicuspidality forbids a word of $A$ ending in $i$. The restriction and the corresponding prohibition for $N$ also forbid a word of $B$ ending in $i$. The inverse monoidal equivalence therefore applies to $A$, $B$ and the epimorphism $A\circ B\twoheadrightarrow N$. Frobenius reciprocity gives a nonzero prefix restriction of $L$ with weight $s_i\wt A$. Its $\theta$ value is $\theta'(\wt A)<0$, a contradiction.

\emph{Case $\theta(\alpha_i)>0$.}
The words of $L$ cannot end in $i$ and the words of its image cannot begin in $i$. Take the last semicuspidal factor $B$, whose $\theta'$ value is positive, and let $A$ be the simple head of the preceding factors. The corresponding Mackey filtration has no mixed term: a nonzero prefix of $B$ has phase at most that of $B$, while a sum of nonzero suffixes from preceding factors has strictly larger phase. The same head and adjunction argument gives $\Res_{\wt A,\wt B}N\simeq A\boxtimes B$, up to grading. Since $\theta'(\alpha_i)<0$, $B$ cannot begin in $i$; the restriction implies the same for $A$. Applying the inverse equivalence to $A\circ B\twoheadrightarrow N$ produces a suffix of $L$ with positive $\theta$ value, contradicting semicuspidality.
\end{proof}

For a graded module $M=\bigoplus_j M_j$, write
\[
 \END_R(M)=\bigoplus_{r\in\Z}
 \{f\in\End_R(M): f(M_j)\subseteq M_{j+r}\text{ for all }j\}
\]
for its total graded endomorphism ring.

\begin{proposition}\label{prop:polynomial-family}
The module $L_V$ is real. It has a finitely generated graded family
$(\Delta,z)$ with $\deg z>0$, finite free over $k[z]$, such that
\[
 \Delta/z\Delta\simeq L_V,\qquad
 \END_{R(\dim V)}\Delta=k[z],\qquad
 \supp\Delta=\supp L_V.
\]
\end{proposition}
\begin{proof}
\emph{Descending to a simple root.}
Start with $L=L_V$, $\beta=\dim V$, and the functional $\theta$
used in \eqref{eq:generic-charge}. The preceding argument shows that
$\beta$ is a positive real root and $L$ is $\theta$ semicuspidal.
If $\beta$ is simple, no reflection is needed. Otherwise retain this
functional and proceed as follows.
Write $h_i$ for the simple coroot, so that
$\ang{h_i}{\beta}=2(\alpha_i,\beta)/(\alpha_i,\alpha_i)$. Since
\[
 (\beta,\beta)=\sum_i\beta_i(\beta,\alpha_i)>0,
\]
there is an $i$ with $\ang{h_i}{\beta}>0$. By \cite[Lemma~3.2.2]{Kleshchev}, $s_i\beta$ is positive because
$\beta\ne\alpha_i$, and
\[
 \operatorname{ht}(s_i\beta)
 =\operatorname{ht}(\beta)-\ang{h_i}{\beta}
 <\operatorname{ht}(\beta).
\]
Also $\theta(\alpha_i)\ne0$. Repeated application of Lemma~\ref{lem:reflect-cusp} sends the actual simple module to a simple root module. At the next step one may choose a new height function positive on
the simple roots, since semicuspidality at total $\theta$ weight zero
does not depend on that choice. Moreover
\[
 \ker(\theta\circ s_i)\cap Q_\Q=\Q s_i\beta,
\]
so the genericity condition is preserved. The descent terminates
because root height is a positive integer.

\emph{Transporting the family.}
A finitely generated graded module of fixed KLR weight has degrees
bounded below: the PBW spanning set has finitely many permutation
factors with bounded negative degrees, and positive polynomial degrees.
At each inverse step, write $L$ for the current simple and $\Delta$
for its polynomial family; at the end $L=L_V$ and $\beta=\dim V$.
At the endpoint take the regular module $R(\alpha_j)=k[z]$. Transport it back along the equivalences, together with
\begin{equation}\label{eq:aff-exact}
 0\longrightarrow \qgr^{\deg z}\Delta
   \xrightarrow{z}\Delta\longrightarrow L\longrightarrow0.
\end{equation}
At each inverse step, the whole family lies in the required domain.
Let $e$ be a forbidden endpoint idempotent. The filtration of
$\Delta/z^N\Delta$ by shifts of $L$ implies
$e(\Delta/z^N\Delta)=0$, since the functor $M\mapsto eM$ is exact.
Consequently
\[
 e\Delta\subseteq\bigcap_{N\ge1}z^N\Delta=0.
\]
The intersection is zero because degrees are bounded below and
$\deg z>0$. Thus the inverse equivalence applies to
\eqref{eq:aff-exact}.

Choose homogeneous lifts $b_1,\ldots,b_d$ of a basis of $L$.
Reduction modulo $z$ expresses a homogeneous element of $\Delta$ as
a linear combination of these lifts plus $z$ times an element of
smaller degree. Induction from the lower degree bound proves that
the $b_j$ generate over $k[z]$. If
\[
 \sum_{j=1}^d f_j(z)b_j=0,\qquad f_j(z)\in k[z],
\]
then reduction modulo $z$ gives $f_j(0)=0$ for every $j$.
Injectivity of $z$ permits division of the relation by $z$.
Iteration makes each $f_j$ divisible by every power of $z$, so each
is zero. Hence $\Delta=\bigoplus_{j=1}^d k[z]b_j$.

Full faithfulness gives
\begin{equation}\label{eq:end-delta}
 \END_{R(\beta)}\Delta=k[z].
\end{equation}
Finite generation ensures that every ungraded endomorphism is a finite sum of homogeneous endomorphisms, so the same equality holds for the ungraded endomorphism ring. The word support of $\Delta$ equals that of $L$, by reduction modulo $z$ and the lower degree bound.

The same monoidal reflection chain sends every $L^{\circ a}$ to a simple single-color nilHecke module up to grading. Hence every $L^{\circ a}$ is simple and $L$ is real; see also \cite[Proposition~2.21]{TW}.
\end{proof}

The family in Proposition~\ref{prop:polynomial-family} satisfies the
remaining affinization condition as follows.

\begin{lemma}\label{lem:center}
The module $\Delta$ just constructed satisfies the central nonvanishing condition for an affinization.
\end{lemma}
\begin{proof}
\emph{Central elements on the generic fiber.}
Put $K=k(z)$, $R_K=R(\beta)\otimes_k K$ and $\Delta_K=\Delta\otimes_{k[z]}K$. Choose a finite $k[z]$-basis of $\Delta$. If $f\in\End_{R_K}\Delta_K$, clearing the denominators of its matrix gives a nonzero $p(z)\in k[z]$ such that $p(z)f$ preserves $\Delta$. It still commutes with $R(\beta)$, and hence \eqref{eq:end-delta} implies $p(z)f=a(z)\id$ for some $a(z)\in k[z]$. Therefore
\[
 \End_{R_K}\Delta_K=K\id.
\]
The commutant of the matrices of a finite set of KLR generators is the kernel of a finite system of $K$-linear equations. Extending scalars to an algebraic closure of $K$ preserves this kernel and its dimension, so the endomorphisms there are still scalar. In particular, every central element acts by a scalar.

\emph{Excluding mixed spectra.}
Consider a joint generalized eigenvalue tuple of the commuting $x_a$ on a nonzero word space. Suppose it contains both zero and nonzero entries. An adjacent zero and nonzero entry can be interchanged invertibly. For distinct colors this follows from $\psi_a^2=Q_{ij}(x_a,x_{a+1})$ and $Q_{ij}(0,b)\ne0$ for $b\ne0$. For equal colors use the nilHecke intertwiner with square one. Thus the zero entries can be moved entirely to the left or entirely to the right.

Let $\gamma$ be the weight of the zero entries. Semicuspidal support gives both $\theta(\gamma)\ge0$ and $\theta(\beta-\gamma)\ge0$. Therefore $\theta(\gamma)=0$. By \eqref{eq:generic-charge}, $\gamma=r\beta$ for a rational
$0<r<1$. Since $\beta$ is a primitive integral root, any rational
multiple of $\beta$ that is integral has integer multiplier.
This is a contradiction. Every joint spectrum is consequently either entirely zero or entirely nonzero.

\emph{Excluding the zero spectrum.}
If an entirely zero spectrum occurs, each positive degree symmetric polynomial in the variables of each color has eigenvalue zero there. These polynomials are central and hence act by scalars on $\Delta_K$, so they act by zero everywhere. They also kill $\Delta$, which is torsion free over $k[z]$.

For each word, the polynomial ring in its strands is finite over the ring generated by the elementary symmetric polynomials in the strands of each color: every strand of color $i$ satisfies the monic polynomial whose coefficients are those elementary symmetric functions. The sums over word idempotents of these functions form a central subalgebra $Z_0$ of $R(\beta)$. There are finitely many words and permutation factors in the PBW spanning set, so $R(\beta)$ is finite as a $Z_0$-module. Modulo the ideal $Z_{0,+}$ of positive degree elements, this gives a finite-dimensional algebra over $k$. Finite generation would then make $\Delta$ finite-dimensional, contradicting its nonzero finite free $k[z]$ structure.

All joint spectra are therefore entirely nonzero. Each $p_i$ is invertible on the generic fiber, and in particular acts nontrivially on $\Delta$.
\end{proof}

Thus each $L_V$ in \eqref{eq:hall-simple} is real and admits an affinization.

\subsection{Rigid sums and simple convolutions}

Two simple modules \emph{strongly commute} if their convolution is
simple.

\begin{lemma}\label{lem:strong}
Let $V,W$ be indecomposable rigid representations such that $V\oplus W$ is rigid. Then $L_V$ and $L_W$ strongly commute.
\end{lemma}
\begin{proof}
Write $\nu=\dim V$, $\mu=\dim W$. The split extension term in the normalized dual Hall product is
\begin{equation}\label{eq:hall-split}
 [V]^*[W]^*=t^{\{E(\mu,\nu)-E(\nu,\mu)\}/2}[V\oplus W]^*.
\end{equation}
Rigidity of $V\oplus W$ excludes all other extension terms. In the Hall number, the automorphism ratio is
\[
 F_{VW}^{V\oplus W}
 \frac{|\Aut V|\,|\Aut W|}{|\Aut(V\oplus W)|}
 =|\Hom(V,W)|^{-1}.
\]
Combining this with the Euler twist and the difference of the $\kappa$ factors gives \eqref{eq:hall-split}. Reversing $V,W$, then using \eqref{eq:kappa}, \eqref{eq:hall-simple}
and injectivity of the KLR character map, gives
\[
 [L_V][L_W]=\qgr^{E(\nu,\mu)-E(\mu,\nu)}[L_W][L_V].
\]
The exponent is integral and both modules are real and admit
affinizations. Thus \cite[Lemma~3.20]{K1} implies strong commutation.
\end{proof}

For a rigid sum $V_1\oplus\cdots\oplus V_s$, the corresponding modules are pairwise strongly commuting, including repeated factors. Every normalized pairwise $R$ matrix is an isomorphism. Their ordered composite is nonzero and an isomorphism. The simple image statement for normal sequences \cite[Lemma~2.10]{K3} proves that the whole convolution is simple.

For a decomposable rigid object, iterating \eqref{eq:hall-split} and the symmetric shuffle twist gives
\begin{equation}\label{eq:rigid-normalization}
 \Omega([\textstyle\bigoplus_i V_i]^*)
 =t^{-\sum_{i<j}E(\dim V_j,\dim V_i)}
   \ch_{t^{-1}}(L_{V_1}\circ\cdots\circ L_{V_s}).
\end{equation}
The exponent is integral. Thus this is the character of a graded shift of a simple module. Equation~\eqref{eq:rigid-normalization} gives the rigid-sum form of Rupel's Conjecture~8.2 for the parameters of Section~\ref{subsec:hall}. This completes the proof of Theorem~\ref{thm:C}.

\section{Feigin realization and localization}
\label{sec:feigin}

We construct an injective map from the localized Grothendieck ring
to the Feigin torus and invertible simple lifts of frozen Laurent monomials.

\subsection{The kernel and localization}

Let $\ii=(i_1,\ldots,i_\ell)$ be a reduced word for a Weyl group
element $w$, with every simple reflection occurring. Let $\mathcal T_\ii$
be the Laurent Feigin torus over $\Z[u^{\pm1}]$, with $t=u^2$.
Set $(\Lambda_\ii)_{rs}=-(\alpha_{i_r},\alpha_{i_s})$ for $r<s$
and extend skew-symmetrically. The generators satisfy
$t_rt_s=t^{(\Lambda_\ii)_{rs}}t_st_r$. We use normalized monomials
\[
 t^{\ba}=t^{-\frac12\sum_{r<s}(\Lambda_\ii)_{rs}a_ra_s}
 t_1^{a_1}\cdots t_\ell^{a_\ell},\qquad \ba\in\Z^\ell.
\]
Thus $t^{\ba}t^{\bb}=t^{\ba^T\Lambda_\ii\bb/2}t^{\ba+\bb}$,
and $[t^{\ba}]$ extracts a coefficient in this basis.
For $\ba\in\N^\ell$, the notation
$e(i_1^{a_1},\ldots,i_\ell^{a_\ell})L$ denotes the corresponding
block restriction, a module over the tensor product of the single-color
KLR algebras. Work over the scalar extension
\[
 K_0(R\gmod)_u:=K_0(R\gmod)
       \otimes_{\Z[\qgr^{\pm1}]}\Z[u^{\pm1}],
 \qquad \qgr\longmapsto u^{-2},\qquad t=u^2.
\]
A \emph{positive formal unit} means $u^r$, $r\in\Z$.
Only the even powers correspond to genuine integer grading shifts.
We represent lifts by classes of actual objects multiplied by these
scalar units. Define
\begin{equation}\label{eq:Xi}
 \Xi_{\ii}:K_0(R\gmod)_u\longrightarrow\mathcal T_\ii,
 \qquad [L]\longmapsto\overline\Psi_{\ii}(\sch(L)),
\end{equation}
where $\overline\Psi_{\ii}$ is the map from the symmetric shuffle
algebra to the Feigin torus, with scalar parameter $t$. Its block-word
formula is \cite[Theorem~6.12]{Feigin}. The commuting Hall--shuffle--Feigin
triangle \cite[Theorem~7.6]{Feigin}, where $\widetilde\Psi_\ii$
is the Hall-to-Feigin map, gives
\[
 \overline\Psi_{\ii}(F_V)=\widetilde\Psi_{\ii}([V]^*).
\]
For the source-adapted doubled word in the representation dictionary
\cite[Theorem~2.5 and Main Theorem~2.9(b)]{BR}, denote this image by
$X_V^{\mathrm{Feigin}}$. For indecomposable rigid $V$, equations
\eqref{eq:kappa} and \eqref{eq:hall-simple} then give explicitly
\[
 \Xi_{\ii}([L_V])=t^{\kappa(\dim V)}X_V^{\mathrm{Feigin}}.
\]

Up to a positive formal unit, the coefficient at $t_1^{a_1}\cdots t_\ell^{a_\ell}$ is
\begin{equation}\label{eq:nilhecke-quotient}
 \frac{\dim_{\qgr}e(i_1^{a_1},\ldots,i_\ell^{a_\ell})L}
 {\prod_k[a_k]_{\qgr^{d_{i_k}}}!}.
\end{equation}
The numerator is the graded dimension of a restriction to a tensor product of single-color nilHecke algebras. The denominator is the graded dimension of its unique simple module
$S$, normalized to be self-dual. A graded composition series of the
restriction $H$ gives
\[
 \dim_{\qgr}H=\sum_{r\in\Z}m_r\qgr^r\dim_{\qgr}S,
 \qquad m_r\in\N.
\]
Consequently the ratio is $\sum_r m_r\qgr^r\in\N[\qgr^{\pm1}]$.

\emph{Detecting the kernel.}
Choose the self-dual representative in each grading-shift orbit of
simple $R$-modules. In the next paragraph, distinct simples mean
distinct such representatives. The kernel of $\Xi_{\ii}$ is taken in
$K_0(R\gmod)_u$. A grading shift changes coefficients, not word support
or the maximal-string tuple.

The maximal-string tuple $a(L)$ is obtained by removing as many initial
$i_1$'s as possible, then as many $i_2$'s as possible from the remaining
simple, and so on. By \cite[Proposition~3.1]{K2}, a simple module has a
nonzero block restriction along $\ii$ precisely when this process reaches
the unit module. In that case, $a(L)$ is the lexicographically largest
point of its Feigin support. Successive maximal restriction shows that the coefficient there is a positive formal unit. Inverse crystal operations recover $L$ from the unit and $a(L)$, so different surviving simples have different largest tuples. Their images are linearly independent over $\Z[u^{\pm1}]$:
in a finite nonzero linear combination, choose the largest of the
distinct leading tuples. Its monomial occurs in only that summand,
with a nonzero coefficient times a unit, so cannot cancel.
Define the submodule of the original Grothendieck ring
\[
 \mathcal I_w=
 \bigoplus_{L:\,\Xi_{\ii}([L])=0}\Z[\qgr^{\pm1}][L].
\]
The direct sum is over the chosen self-dual representatives.
Thus
\begin{equation}\label{eq:Xi-kernel}
 \ker\Xi_{\ii}=
 \mathcal I_w\otimes_{\Z[\qgr^{\pm1}]}\Z[u^{\pm1}].
\end{equation}

\emph{Inverting determinantial modules.}
Let $\varpi_j$ be the $j$th fundamental weight and let
$C_j=\mathsf M(w\varpi_j,\varpi_j)$ be the corresponding determinantial
simple module. Denote by $\mathcal L_w$ the braider localization of
$R\gmod$ obtained by inverting these modules, and by
$Q_w:R\gmod\longrightarrow\mathcal L_w$ its localization functor.
We use the localization of the whole category in the general-type
diagram of \cite[Remark~3.6]{K2}, constructed in \cite{K1}.
Proposition~3.3 of \cite{K2}, with its full support hypothesis, identifies the objects killed by the localization with those having all the block restrictions above equal to zero. Hence its Grothendieck kernel is $\mathcal I_w$, a two-sided ideal
of $K_0(R\gmod)$; equation~\eqref{eq:Xi-kernel} describes this kernel
after scalar extension. Proposition~4.8 and Theorem~5.9 of \cite{K1}, together with the general type diagram in \cite[Remark~3.6]{K2}, identify the localized Grothendieck ring as
\begin{equation}\label{eq:local-K0}
 K_0(\mathcal L_w)\simeq
 \left(K_0(R\gmod)/\mathcal I_w\right)[[C_j]^{-1}:j\in I].
\end{equation}
Localization is exact and sends a simple to a simple or zero. Every localized object is the image of a finite-dimensional module tensored with inverses of the $C_j$. It has finite length, and its class is a nonnegative graded sum of simple classes.

\subsection{Frozen variables}

For a dominant weight $\lambda$, block restrictions of the
determinantial module and coefficients of the quantum minor are both
detected by raising operators on the extremal weight line. The symbol
$t_\lambda$ below is the torus monomial attached to $\lambda$ in
\cite[Section~6]{BR}; in particular it is not a power of the scalar $t$.
Here $\Psi_\ii$ denotes the Feigin map on the quantum coordinate
algebra used in that paper, applied below to quantum minors.

\begin{lemma}\label{lem:frozen-support}
Let $\ii=(i_1,\ldots,i_\ell)$ be a reduced expression of $w$, and let $\lambda$ be dominant. Put $C_\lambda=\mathsf M(w\lambda,\lambda)$ and $\nu=\lambda-w\lambda$. For every $\ba\in\N^\ell$ with $\sum_k a_k\alpha_{i_k}=\nu$,
\[
 e(i_1^{a_1},\ldots,i_\ell^{a_\ell})C_\lambda\ne0
 \quad\Longleftrightarrow\quad
 [t^{\ba}]\Psi_{\ii}(\Delta_{w\lambda})\ne0.
\]
Consequently $\Xi_{\ii}([C_\lambda])$ is a positive formal unit times $t_\lambda^{-1}$.
\end{lemma}
\begin{proof}
\emph{A common coefficient test.}
We compute both supports in the integrable highest weight module. Write $V_z(\lambda)$ for this module at a formal parameter $z$, with highest vector $v_\lambda$, and choose a nonzero vector $v_{w\lambda}$ on its one-dimensional extremal weight space. Define $m_{\ba}(z)$ by
\begin{equation}\label{eq:raising-coefficient}
 E_{i_\ell}^{(a_\ell)}\cdots E_{i_1}^{(a_1)}v_{w\lambda}
       =m_{\ba}(z)v_\lambda.
\end{equation}
Changing the normalization of $v_{w\lambda}$ multiplies every $m_{\ba}$ by the same nonzero scalar and does not change its zero set.

\emph{The categorical coefficient.}
Use the cyclotomic quotient with relations on the rightmost strand, as in \cite[Section~1.3]{K1}. Its functor $E_i^\lambda$ removes a leftmost $i$, so the order of functors associated with the word $i_1^{a_1}\cdots i_\ell^{a_\ell}$ is exactly the order in \eqref{eq:raising-coefficient}. The module $C_\lambda$ is the cyclotomic module constructed in \cite[Section~3.3]{K1}, inflated to $R(\nu)$. By \cite[Theorem~1.3]{K1}, the cyclotomic Grothendieck group, extended to $\Q(\qgr)$, is the integrable highest weight module. Over this field the integral and dual integral forms have the same span. The nonzero class of $C_\lambda$ lies on the extremal weight line $w\lambda$.

Divided restriction extracts the graded multiplicity space for the unique simple module over each single-color nilHecke algebra. Thus
\[
 (E_{i_\ell}^{\lambda})^{(a_\ell)}\cdots
 (E_{i_1}^{\lambda})^{(a_1)}C_\lambda
\]
is zero precisely when the block restriction in the statement is zero. The grading normalizations in the categorical action multiply each operator on a fixed weight space by a nonzero power of $\qgr$; they cannot change this condition. The resulting object is a finite-dimensional graded vector space, whose class vanishes precisely when the object vanishes. It follows that
\begin{equation}\label{eq:categorical-zero}
 e(i_1^{a_1},\ldots,i_\ell^{a_\ell})C_\lambda=0
 \quad\Longleftrightarrow\quad m_{\ba}(t^{-1})=0.
\end{equation}
The bar isomorphism $V_t(\lambda)\to V_{t^{-1}}(\lambda)$ fixes $E_i,F_i$ and the highest vector, and preserves each weight space. Choose extremal vectors compatibly with this isomorphism. Then $m_{\ba}(t^{-1})=0$ if and only if $m_{\ba}(t)=0$. The operator order is preserved.

\emph{The quantum-minor coefficient.}
We now compute the other side in the realization of \cite[Section~6.1]{BR}, using $t$ for its quantum parameter. For a vector $y$ of weight $\mu$ in $V_t(\lambda)\subset U_t(\mathfrak b_+)^*$, Lemma~6.1 of that paper gives
\[
 E_i(yv_{-\lambda})=t^{-(\alpha_i,\lambda)}E_i(y)v_{-\lambda}.
\]
The weight after applying $E_i$ is $\mu+\alpha_i-\lambda$. Hence, with $\partial_i=K_i^{-1/2}E_i$,
\begin{equation}\label{eq:one-step-factor}
 \partial_i(yv_{-\lambda})
 =t^{-\frac12(\alpha_i,\mu+\lambda+\alpha_i)}E_i(y)v_{-\lambda}.
\end{equation}
This identity holds on the whole weight space, including vectors killed by $E_i$.

On each weight space the factor in \eqref{eq:one-step-factor} is an invertible power of $t$. In the ambient algebra of \cite[(6.1)]{BR},
$v_\lambda v_{-\lambda}=v_0=1$. Thus the highest weight vector
after multiplication by $v_{-\lambda}$ is identified with a scalar.
Iterating in the order of \eqref{eq:raising-coefficient} and dividing by the same quantum factorials therefore gives
\[
 \partial_{i_\ell}^{(a_\ell)}\cdots\partial_{i_1}^{(a_1)}
 (v_{w\lambda}v_{-\lambda})
 =t^{\eta(\ba)}m_{\ba}(t)
\]
for some $\eta(\ba)\in\frac12\Z$. By \cite[Proposition~6.14]{BR}, the coefficient $[t^{\ba}]\Psi_{\ii}(\Delta_{w\lambda})$ differs from this value by a nonzero normalization factor. Hence
\begin{equation}\label{eq:br-all-coefficients}
 [t^{\ba}]\Psi_{\ii}(\Delta_{w\lambda})=0
 \quad\Longleftrightarrow\quad m_{\ba}(t)=0.
\end{equation}
Together with \eqref{eq:categorical-zero} and parameter inversion, this proves the support equivalence for every $\ba$.

\emph{The monomial image.}
By \cite[Proposition~6.16]{BR}, $\Psi_{\ii}(\Delta_{w\lambda})=t_\lambda^{-1}$. Therefore the block support of $C_\lambda$ is the single exponent of this monomial. The factor $t^{\kappa(\nu)}$ in $\sch$ and the nonzero factors in the shuffle-to-Feigin map preserve this support. Its unique coefficient is a positive formal unit by the maximal-string calculation preceding the lemma. Substitution $t=u^2$ gives the assertion over $\Z[u^{\pm1}]$.
\end{proof}

Apply Lemma~\ref{lem:frozen-support} to $\lambda=\varpi_j$. We obtain
\begin{equation}\label{eq:frozen-image}
 \Xi_{\ii}([C_j])=u^{s_j}t_{\varpi_j}^{-1},\qquad s_j\in\Z.
\end{equation}

We check that the seed frame of the representation dictionary preserves
the frozen Laurent lattice of the standard Feigin seed.

Lemma~6.15 of \cite{BR} identifies $t_{\varpi_j}$ with the frozen variable at the last occurrence of $j$ in the standard Feigin seed. For the rest of this subsection specialize to $\ii=(\ii_0,\ii_0)$, as in the representation dictionary. This dictionary uses the seed $\Sigma_{\ii}^-$. Relabel $\ii_0=(1,\ldots,n)$ and let $f_k=\ee_{n+k}$ be the basis vector at the last occurrence of $k$. In the notation of \cite[(2.10), (4.15), Lemma~4.10]{BR}, the additional map $\rho_{\ii}^-$ restricts to
\begin{equation}\label{eq:frozen-lattice}
 \rho_{\ii}^-(f_k)
 =f_k-\sum_{\ell\le k}a_{\ell k}f_\ell
 =-f_k-\sum_{\ell<k}a_{\ell k}f_\ell,
 \qquad 1\le k\le n,
\end{equation}
where $(a_{\ell k})$ is the Cartan matrix. In particular, the frozen sublattice
$F=\bigoplus_k\Z f_k$ is preserved. The restriction matrix is integral triangular with diagonal entries $-1$, hence unimodular. The new frozen exponent vectors in the Feigin coordinates are
$\varphi_{\ii}^{-1}\rho_{\ii}^-(f_k)$, whereas the standard frozen variables have exponents $\varphi_{\ii}^{-1}(f_k)$; see \cite[Section~7.1]{BR}. Applying $\varphi_{\ii}^{-1}$ to \eqref{eq:frozen-lattice} expresses each new frozen variable as a normalized Laurent monomial in the standard frozen variables, and the integral inverse gives the converse. Together with \eqref{eq:frozen-image}, this expresses every positive
and negative frozen power in the required seed as the image of an
invertible simple class times a positive formal unit.

\begin{proposition}\label{prop:localized-realization}
For a reduced word $\ii$ with full support, $\Xi_\ii$ extends to an
injective homomorphism
\[
 K_0(\mathcal L_w)\otimes_{\Z[\qgr^{\pm1}]}\Z[u^{\pm1}]
 \lhook\joinrel\longrightarrow\mathcal T_\ii,
 \qquad \qgr\longmapsto u^{-2}.
\]
For the doubled word, every frozen Laurent monomial of
$\Sigma^-_\ii$ is the image of an invertible simple class times $u^r$.
Nonzero localized simples have no nonzero grading period.
\end{proposition}
\begin{proof}
By \eqref{eq:Xi-kernel}, the induced map on the quotient by
$\mathcal I_w$ is injective. Equation~\eqref{eq:frozen-image} sends each
localizing class to an invertible monomial, so the localization remains
injective. The frozen assertion follows from
\eqref{eq:frozen-lattice}. A grading period $a\ne0$ would give
$u^{-2a}f=f$ for the nonzero image $f$ of a simple class, which is
impossible in the Laurent torus.
\end{proof}

\subsection{A valued rank-two example}

Take
\[
 B=\begin{pmatrix}0&2\\-1&0\end{pmatrix},\qquad
 D=\diag(1,2),\qquad
 A=\begin{pmatrix}2&-2\\-1&2\end{pmatrix},\qquad \ii=(1,2,1,2).
\]
The word $\ii$ is reduced. Let $V$ have dimension $(2,1)$, with arrow
map an $\F_q$-linear isomorphism $\F_q^2\to\F_{q^2}$.
Then $\End(V)\simeq\F_{q^2}$ and $E(\dim V,\dim V)=2$, so $V$ is
indecomposable and rigid. Its only flag word is $112$, with $q+1$
flags. Thus Proposition~\ref{prop:normalization} gives
\[
 F_V=(t+t^{-1})\,112=\ch_{t^{-1}}L_V,\qquad
 \kappa(\dim V)=1.
\]
Dividing by the single-color factorials in the block formula gives
\begin{equation}\label{eq:example-feigin}
 X_V^{\mathrm{Feigin}}
 =t^{(2,1,0,0)}+t^{(2,0,0,1)}
 +(t+t^{-1})t^{(1,0,1,1)}+t^{(0,0,2,1)},
 \qquad \Xi_\ii([L_V])=tX_V^{\mathrm{Feigin}}.
\end{equation}
Here $t^{\ba}$ denotes a normalized torus monomial.
For the negative principal seed, $M(a)=t^{\Phi a}$ with
\[
 \Phi=\varphi_\ii^{-1}\rho^-_\ii
 =\begin{pmatrix}
 -1&-2&1&-2\\0&-1&1&-1\\0&0&1&0\\0&0&0&1
 \end{pmatrix},\qquad
 \Phi^T\Lambda_\ii\Phi
 =\begin{pmatrix}0&2&0&0\\-2&0&0&0\\0&0&0&0\\0&0&0&0\end{pmatrix}.
\]
Consequently \eqref{eq:example-feigin} becomes
\[
 X_V=M(0,-1,0,0)+M(-2,-1,0,1)
 +(t+t^{-1})M(-2,0,1,1)+M(-2,1,2,1).
\]
If $Z_1,Z_2$ are the standard frozen variables, the frozen variables
of this seed are $Z_1^{-1}$ and $Z_1^2Z_2^{-1}$; they commute here.
Finally,
\[
 \binom{B}{-I}^{\!T}\Phi^T\Lambda_\ii\Phi=(2D\ \ 0),
 \qquad t+t^{-1}=u^2+u^{-2}.
\]
This exhibits both the frozen lattice change and the parameter
conversion used in the general argument.

\section{Mutation-acyclic positivity}
\label{sec:proof}

We first work in irreducible infinite type; the final subsection reduces
the remaining acyclic cases to this setting.

\subsection{A reference seed avoiding finitely many variables}

A \emph{Coxeter belt} is obtained by repeating a sequence of mutations
at sources in a topological order. A completed period means that every
mutable direction has been mutated once in that order.

\begin{lemma}\label{lem:belt}
Let $B$ be acyclic and suppose that its associated Cartan matrix is irreducible and of infinite type. There is a Coxeter belt of acyclic seeds whose clusters at completed periods have pairwise disjoint sets of coefficient-free classical mutable variables. In particular, for any prescribed finite set of cluster variables, one can choose a completed period whose initial mutable variables avoid all their coefficient-free classical specializations. Along the same mutation words, the prescribed variables are then noninitial in every compatible realization of the principal pattern.
\end{lemma}
\begin{proof}
Relabel so that $B_{ij}\ge0$ for $i<j$. Write $|B|=U+L$ with strictly upper and lower triangular parts, and put
\[
 \Gamma=(I-U)^{-1},\qquad c=s_1\cdots s_n=-\Gamma(I-L).
\]
Mutate successively at the sources $1,\ldots,n$. Every completed period restores the same principal matrix.

\emph{Valuation vectors along the belt.}
To distinguish variables, specialize to the classical coefficient-free pattern of this principal matrix. Let $\delta_k$ be the column whose $j$th entry is minus the valuation
of the current $k$th variable in the original variable $x_j$ (the other
original variables being coefficients). The rational expressions contain no subtraction, so their valuations satisfy exactly
\begin{equation}\label{eq:valuation}
 \delta_k'=-\delta_k+\max\left(0,\sum_i|B_{ik}|\delta_i\right),
\end{equation}
with componentwise maximum. Initially the column matrix is $-I$. During the first period, after mutation at $k$ the new column is $\ee_k+\sum_{i<k}B_{ik}\delta_i$: the previous columns are supported on earlier coordinates, while the still negative unit columns occupy later coordinates and are cut off by the componentwise maximum. Thus the first completed period has column matrix $\Gamma$. In a later source period, provided the old and already updated columns are nonnegative, the maximum is the nonnegative branch. Writing $\mathcal D=(\delta_1\ \cdots\ \delta_n)$, the column equations are
\[
 \mathcal D_{\rm new}(I-U)=-\mathcal D_{\rm old}(I-L).
\]
Starting from $\mathcal D_{\rm old}=\Gamma$, this gives $\mathcal D_{\rm new}=c\Gamma$; starting from $c^r\Gamma$ gives $c^{r+1}\Gamma$. The positive-root argument below verifies the nonnegative assumption at each intermediate step.

\emph{Distinctness and avoidance.}
For the first Coxeter word put
\[
 \beta_k=s_1\cdots s_{k-1}\alpha_k=\Gamma\ee_k,
 \qquad 1\le k\le n.
\]
The equality follows by applying the reflections in reverse order:
the earlier coordinates satisfy the same triangular recurrence as
the columns of $(I-U)^{-1}$. In the $(r+1)$st period the new column
at step $k$ is $c^r\beta_k$. Indeed, substitution in the column
recurrence gives this formula, starting with $r=0$; the columns not
yet changed retain their values from the preceding period.
Speyer's theorem \cite[Theorem~1]{Speyer} says that every power of
this Coxeter word is reduced. Its successive inversion roots are
exactly $c^r\beta_k$, and hence are positive and pairwise distinct.
Inductively, after the first period both the unchanged and the
already changed columns are positive roots, so the sum inside the
maximum in \eqref{eq:valuation} is nonnegative. The linear recurrence
is therefore valid at each intermediate step. Distinct roots give
distinct valuation vectors, so distinct completed periods share no
mutable variable.

Each prescribed coefficient-free classical specialization can occur in at most one completed period. Exclude those finitely many periods and choose a remaining seed $S$. If a corresponding variable in another compatible realization were initial relative to $S$, its coefficient-free classical specialization would be one of the initial variables of $S$, contrary to the choice. This proves the final assertion.
\end{proof}

\subsection{Simultaneous transport to negative principal coefficients}

We transport the simultaneous cluster-character correspondence from
positive principal coefficients to the negative principal coefficients
of the Feigin seed.
A representation is \emph{basic} if its indecomposable summands are
pairwise nonisomorphic. A basic rigid representation is called
\emph{locally tilting} if its number of indecomposable summands equals
the number of vertices in its support, as in \cite[Section~3]{RupelCC}.
It is full tilting when its support is all $n$ mutable vertices.

\begin{lemma}\label{lem:simultaneous}
Let $B$ be acyclic, and use the same finite mutation word in realizations with exchange matrices $P^+=\binom BI$ and $P^-=\binom B{-I}$. In the negative principal realization used by the Feigin dictionary, the representations corresponding to the noninitial members of the resulting cluster are the same summands of one locally tilting representation as in the positive principal realization. They are therefore pairwise Ext orthogonal. If all members are noninitial, their sum is a full rigid tilting representation.
\end{lemma}
\begin{proof}
\emph{Step 1: compare the exponent vectors.}
We compare the complete cluster characters, including frozen coordinates. Write $\nu=\dim V$, let $e$ be the dimension vector of a subrepresentation, and put $f=\nu-e$. For the extended valued quiver define $(x^*)_j=E(x,\alpha_j)/d_j$ and $({}^*x)_j=E(\alpha_j,x)/d_j$. Thus the mutable vector $g_V$ has entries $(g_V)_j=-E(\nu,\alpha_j)/d_j$. In the convention of \cite[Definition~5.1]{RupelCC}, the cluster character has the following exponents for the two frozen arrow orientations:
\begin{equation}\label{eq:sign-exponents}
 a_V^+(f)=(g_V+Bf,f),\qquad
 a_V^-(f)=(g_V+Bf,\nu-f).
\end{equation}
To check the frozen parts, use the exponent $-e^*-{}^*(\nu-e)$. In the positive principal quiver, the frozen arrow is $n+i\to i$, so its frozen coordinate is $(\nu-e)_i=f_i$. Reversing this arrow gives the coordinate $e_i=\nu_i-f_i$. Mutable Euler entries do not change. The coefficients in both based expressions are the same Grassmannian counts with the same Euler factor: at Hall parameter $t$, they are $t^{-E(e,\nu-e)}|\operatorname{Gr}_e V|$. Only the exponent changes. We work generically; the rigid counting polynomials give these identities at the formal parameter.

\emph{Step 2: determine the tropical denominator.}
To identify these characters with the mutation variables, use the positive principal pattern. The simultaneous seed theorem \cite[Section~7, Theorem~7.3]{RupelCC} gives the representations $V$ along the prescribed word. The classical principal $F$ polynomial has support contained in $0\le f\le\nu$ and contains both $f=0$ and $f=\nu$, since the whole and the zero subrepresentations exist. Both endpoint coefficients equal $1$, in the classical $F$ polynomial as well as in the based cluster character.

Write the classical polynomial as
\[
 F(y)=\sum_{0\le f\le\nu}A_fy^f,\qquad A_\nu=1,
\]
with $A_f\in\Z$. Substitute $y_j=z_j^{-1}$, where the $z_j$ are the frozen variables. Fix $j$ and view this as a Laurent polynomial in $z_j$ over the rational function field of the remaining variables. No $z_j$ exponent is below $-\nu_j$, and its coefficient at that degree is
\[
 \sum_{f_j=\nu_j}A_f\prod_{k\ne j}z_k^{-f_k}.
\]
This coefficient is nonzero: the term $f=\nu$ has coefficient one, and different vectors with $f_j=\nu_j$ give different remaining monomials. The $z_j$ valuation is therefore exactly $-\nu_j$.

This valuation also computes the tropical evaluation of the subtraction-free rational expression defining the classical $F$ polynomial. Specialize the other variables to generic positive real numbers for which the displayed lowest coefficient is nonzero. In a subtraction-free rational expression, leading coefficients of nonzero summands are positive; addition takes the minimum of valuations, multiplication adds them, and division subtracts them. Thus its tropical valuation equals its ordinary valuation at this specialization, namely $-\nu_j$. This works for every $j$, so the tropical denominator has frozen exponent $-\nu$. Definition~3.7 of \cite{Tran} consequently gives the extended $g$ vector $(g_V,\nu)$ in the negative realization. Lemma~\ref{lem:transport} now gives the identical based coefficients, with exponent
\[
 (g_V,\nu)+P^-f=a_V^-(f).
\]
Equation~\eqref{eq:sign-exponents} identifies this actual variable with the negative principal cluster character of the same $V$, which is the character used in \cite[Theorems~2.5 and~6.11, Section~7.1]{BR}.

In the Feigin application the compatible diagonal is $2D$ and $t=u^2$. One may first use the positive principal character theorem in its canonical diagonal-$D$ realization with parameter $t$, substitute $t=u^2$, and then use Lemma~\ref{lem:transport} for diagonal $2D$. The comparison thus takes place in integral compatible realizations.

\emph{Step 3: retain the entire cluster.}
Initial members also agree under this correspondence: their $F$ polynomial is $1$ and their extended $g$ vector is the corresponding mutable basis vector, so coefficient transport preserves them. Conversely, for nonzero $V$ the two distinct endpoint exponents in \eqref{eq:sign-exponents} preclude an initial monomial. Apply the calculation to each noninitial member of the same target cluster, using the same word. The positive principal simultaneous seed theorem supplies one locally tilting representation, and the calculation keeps each of its summands unchanged. Thus the negative principal representations are pairwise Ext orthogonal. When no initial member remains, there are $n$ distinct summands.
A basic rigid representation has at most as many summands as support
vertices, so their support is all $n$ vertices.
\end{proof}

\subsection{Composition multiplicities at an arbitrary target}

\emph{Choosing a common realization.}
Fix a cluster variable $X$ and a target seed $T$ with mutable cluster
$Y_1,\ldots,Y_n$ in an
irreducible infinite acyclic pattern. By the final assertion of
Lemma~\ref{lem:belt}, choose a common reference seed $S$ relative to which
$X,Y_1,\ldots,Y_n$ are all noninitial in the Feigin realization used below. Let $\ii_0$ be its source topological word and $\ii=(\ii_0,\ii_0)$. This double word is reduced by Speyer's theorem and has full support.

Theorem~2.5 and Main Theorem~2.9(b) of \cite{BR} identify these
noninitial variables with the Feigin images of exceptional valued
representations. Lemma~\ref{lem:simultaneous} places the representations
of the target variables in one rigid tilting object. We use these
representations to lift target monomials as follows.

\begin{lemma}\label{lem:target-lifts}
In this common realization, $X$ and every based target monomial
$M_T(b)$ with $b_i\ge0$ for $1\le i\le n$ lift to simple localized
classes times powers of $u$. Distinct exponent vectors $b$ give
distinct grading-shift orbits of simple objects.
\end{lemma}
\begin{proof}
Theorem~\ref{thm:C} provides the simple lift of $X$ and the simple
convolutions for nonnegative mutable powers. Tensoring with the
invertible frozen lifts of Proposition~\ref{prop:localized-realization}
preserves simplicity. Normalizing the products changes their classes
by powers of $u$. If two lifts were grading shifts of one another,
their torus images would be proportional, contradicting the linear
independence of the based target monomials.
\end{proof}

\emph{Clearing denominators.}
By the BZ Laurent phenomenon, in the parameter $u$ appropriate to this realization,
\[
 X=\sum_a c_a(u)M_T(a),\qquad c_a(u)\in\Z[u^{\pm1}],
\]
with finite nonempty support $A=\{a:c_a(u)\ne0\}$. Choose $p\in\Z^m$ by
\[
 p_i=\max\left\{0,-\min_{a\in A}a_i\right\}\quad(1\le i\le n),
 \qquad p_i=0\quad(i>n).
\]
Then $p_i\ge0$ and $a_i+p_i\ge0$ for every $a\in A$ and $1\le i\le n$.
Thus the preceding lifting statement applies both to $M_T(p)$ and to
each $M_T(a+p)$. Right multiplication yields
\begin{equation}\label{eq:clear}
 XM_T(p)=\sum_a c_a(u)u^{a^T\Lambda_Tp}M_T(a+p).
\end{equation}
\emph{Comparing simple classes.}
Perform this comparison in
\[
 K_0(\mathcal L_w)\otimes_{\Z[\qgr^{\pm1}]}\Z[u^{\pm1}],
 \qquad \qgr\longmapsto u^{-2},
\]
where $\mathcal L_w$ is the localized finite-length category. Choose one representative $U$ in each orbit of simple objects under genuine grading shift. There are no nonzero grading periods, as proved in Section~\ref{sec:feigin}. The Jordan--H\"older theorem therefore gives
\[
 K_0(\mathcal L_w)=\bigoplus_U\Z[\qgr^{\pm1}][U].
\]
The extension is free, hence flat: $\Z[u^{\pm1}]$ has basis $1,u$ over $\Z[u^{\pm2}]$. Consequently the scalar-extended group is $\bigoplus_U\Z[u^{\pm1}][U]$. An actual object $H$ has graded composition multiplicities $m_{H,U}(\qgr)\in\N[\qgr^{\pm1}]$. For every integer $r$,
\[
 u^r[H]=\sum_U u^rm_{H,U}(u^{-2})[U],\qquad
 u^rm_{H,U}(u^{-2})\in\N[u^{\pm1}].
\]
Thus multiplication by every $u^r$ preserves the scalar-extended positive cone.

Each monomial $M_T(a+p)$ on the right of \eqref{eq:clear} lifts to $u^{r_a}[U_a]$, where the $U_a$ are pairwise distinct shift-orbit representatives. For the left side, choose simple localized objects $L_X,L_p$ and
integers $r,s$ such that
\[
 X=\Xi_{\ii}(u^r[L_X]),\qquad M_T(p)=\Xi_{\ii}(u^s[L_p]).
\]
Multiplicativity gives
\[
 XM_T(p)=\Xi_{\ii}\bigl(u^{r+s}[L_X\circ L_p]\bigr).
\]
Here $L_X\circ L_p$ is an actual object of the finite-length category
$\mathcal L_w$; it need not be simple. Its composition multiplicities,
multiplied by the positive formal unit $u^{r+s}$, are nonnegative as
above. Injectivity of $\Xi_{\ii}$ on the scalar-extended localized
Grothendieck ring identifies this class with the lifted right side
of \eqref{eq:clear}. Set $H=L_X\circ L_p$. Comparison of the
coefficient of $[U_a]$ gives
\[
 u^{r+s}m_{H,U_a}(u^{-2})=c_a(u)u^{a^T\Lambda_Tp+r_a}.
\]
The left side belongs to $\N[u^{\pm1}]$. Multiplication by a Laurent
monomial only shifts degrees, so $c_a(u)\in\N[u^{\pm1}]$.

\emph{Returning to the prescribed quantization.}
In the Feigin coordinates, based multiplication is $t^{\Lambda_{\ii}/2}$. If the seed frame is $M_\Sigma(a)=t^{\Phi a}$, its form is
\[
 \Lambda_\Sigma=\Phi^T\Lambda_{\ii}\Phi.
\]
For the doubled source-adapted word $\ii=(1,\ldots,n,1,\ldots,n)$,
Section~7.1 of \cite{BR} gives
$\Phi=\varphi_\ii^{-1}\rho_\ii^-$ and
$\bt_\Sigma=\binom{B}{-I_n}$. Its exchangeable positions are exactly
$1,\ldots,n$, as required in \cite[Proposition~4.9]{BR}.
Writing $b_k^-$ for the $k$th column of $\bt_\Sigma$, that proposition gives
\[
 \Lambda_\ii(\Phi b_k^-,\Phi\ee_\ell)=2d_k\delta_{k\ell}
 \quad(1\le k\le n,\ 1\le\ell\le2n),
 \qquad
 \bt_\Sigma^T\Lambda_\Sigma=(2D\ \ 0).
\]
After $t=u^2$, this is an ordinary integral BZ realization with compatible diagonal $2D$. Apply Lemma~\ref{lem:transport} at the actual target to obtain canonical $2D$ positivity, then Lemma~\ref{lem:descent} to obtain canonical $D$ positivity, and finally Lemma~\ref{lem:transport} again to recover any prescribed realization.

\subsection{Finite type, reducible matrices and zero edges}

The case of no mutable directions is vacuous. Let $B,D$ be acyclic compatible principal data with $n\ge1$. Put $L=\operatorname{lcm}(d_1,\ldots,d_n)$ and adjoin a new source vertex $0$ with
\[
 \widehat D=\diag(L,d_1,\ldots,d_n),\qquad
 \widehat B_{0i}=2d_i,\quad \widehat B_{i0}=-2L.
\]
Retain the old principal block $B$. The new data are integral, acyclic, connected and skew-symmetrizable. The Cartan product on every new edge is $4Ld_i\ge4$, so the Cartan matrix is of infinite type. The preceding argument applies.

Take an integral compatible realization of the enlarged data.
Freeze direction $0$: delete its mutable column and retain its torus
generator among the frozen variables. After reordering the remaining
mutable directions first, compatibility restricts to
\[
 \widetilde B_{\mathrm{fr}}^T\widehat\Lambda=(D\ \ 0).
\]
Every mutation word in the original directions gives the same seeds
in this frozen pattern as in the enlarged pattern. The established
positivity therefore applies at each of its targets.
Lemma~\ref{lem:transport}, rooted at that target, gives positivity
for every realization of the original principal data.

A mutation-acyclic pattern can be rooted at an acyclic seed and every specified source and target retained. This proves Theorem~\ref{thm:B}. In particular, rank-two quantum cluster patterns satisfy the same
positivity statement, with arbitrary additional coordinates treated
as frozen.

\end{document}